%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=22mm,top=17mm,bottom=18mm]{geometry}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{seamlemma}{Seam lemma}
\title{Quadratic Signature Chains in Planar Corridors\\and Radial-Geodesic Fans}
\author{Nuutti Kuosa}
\date{8 December 2026}
\hypersetup{pdftitle={Quadratic Signature Chains in Planar Corridors and Radial-Geodesic Fans},pdfauthor={Nuutti Kuosa}}
\begin{document}
\maketitle

\begin{abstract}
Van der Zanden's corridor chain theorem bounds the number of strict
changes of a prefix signature by $5h^2+2h$, where $h$ is the number of
terminals. We show that the quadratic order is attained by planar
corridors with no apices and with the terminals in the same track
order on opposite sides of a disk. With $p=h/2$ tracks, our construction
forces at least $\lfloor(p-2)^2/4\rfloor$ strict changes. Each stage
introduces a wider grid cell and then repeats the same thin cell. A
path decomposition accommodates a short tail. A longer tail forces
a larger bag, as we prove both by a bramble and by van der Zanden's
saturation theorem. We then close an adapted corridor into a
3-connected plane graph. Its seams give a family of radial geodesics
with a strictly decreasing chain of piece signatures of length
$\Theta(r^2)$ for $r=2p$. This matches the upper bound based on the
fan geometry and strict signatures. The host admits an application of
van der Zanden's reduction rule. Tightness for reduced hosts remains
open.
\end{abstract}

\section{Corridors and signatures}

We use van der Zanden's definitions~\cite{vdz}. An apex-free cell has
disjoint labelled end sets $L=(\ell_1,\ldots,\ell_p)$ and
$R=(r_1,\ldots,r_p)$. It contains pairwise vertex-disjoint tracks from
$\ell_i$ to $r_i$, each meeting the ends only at its endpoints.
Concatenation identifies right ends with equally indexed left ends.
A crossbar is a connected subgraph containing all left ends and
avoiding the right ends. A crossbar sequence needs a crossbar in each
cell after the first. Our cells all have one.

The signature $\Sigma(Y)$ of a corridor $Y$ uses its two outer ends as
terminals. A torso on a retained set $U$ keeps $Y[U]$ and makes the
neighborhood of every component of $Y-U$ a clique. For the terminal
set $S$ write $\rho(Y,S)$ for the smallest maximum bag size of a
tree decomposition of a torso on $U\supseteq S$~\cite[\S20]{vdz}.
Using $U=S$ shows $\rho(Y,S)\le h$. We write $\rho(Y)$ when $S$
is understood.

The signature determines $\rho(Y)$. For $b\le h$, it contains a
characteristic with all size labels at most $b$ exactly when
$\rho(Y)\le b$. To see this, restrict a decomposition to the trunk
of Lemma~10.1 of~\cite{vdz}, with at most $h$ leaves. A torso of a
torso is a torso of $Y$, by splitting paths at retained vertices.
The trunk records terminal labels and bag sizes. Typicalization
preserves equivalence and the size bound. Conversely, dominance
compares every witness bag with a characteristic size at least
as large (Definitions 10.2 and 10.6 of~\cite{vdz}).

A strict prefix change is an index $i\ge2$ with
$\Sigma(Y_1\cdots Y_i)\ne\Sigma(Y_1\cdots Y_{i-1})$. These
signatures are nested by Lemma~8.5 of~\cite{vdz}. If labelled
prefixes $P,P'$ have equal signatures, then
$\Sigma(PC)=\Sigma(P'C)$ for any cell $C$ with matching ends
(S4, Theorem~14.1 of~\cite{vdz}). Indeed, the shared right ends
and the global terminals inside the prefix are all prefix terminals.
We use $\rho$ to distinguish two signatures and S4 to propagate
equality of full signatures through repeated additions.

\begin{theorem}\label{thm:main}
For every $p\ge6$ there is an apex-free crossbar sequence with $p$
tracks, $2p-1+\lfloor(p-2)^2/4\rfloor$ cells, and a strict
prefix-signature change at every step after the first $2p-1$ cells.
Its concatenation embeds in a disk with the terminal order
$\ell_1,\ldots,\ell_p,r_p,\ldots,r_1$ and has $O(p^3)$ vertices.
Consequently the maximum number of strict changes among apex-free
crossbar sequences with this disk embedding is $\Theta(h^2)$ for $h=2p$.
\end{theorem}

\section{A short tail admits small bags}

The thin cell $Q$ is the two-column, $p$-row grid with its two columns
as ends. The matching edges are the tracks. For $2\le q\le p-2$,
the cell $E_q$ contains a $2q$-by-$2q$ square grid. Number the rows
from top to bottom. Attach $\ell_i$
to the leftmost vertex of row $2i$ and $r_i$ to the rightmost vertex
of row $2i-1$, for $1\le i\le q$. A track goes across row $2i$,
up one edge, and exits to $r_i$. Below the grid put the $p-q$
single-edge tracks $\ell_i r_i$, $q<i\le p$. Join consecutive
left ends by a path to give the crossbar. This draws each cell in a
rectangle with both ends in track order. Draw the crossbar edges just
inside the boundary if needed. Gluing rectangles in order shows the
claimed disk embedding. Parallel copies of an edge at a seam are
identified.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=6.9mm,y=5.1mm, every node/.style={font=\small}]
  \foreach \k in {1,2,3,4} {
    \draw[thin,black!55] (1,\k)--(4,\k) (\k,1)--(\k,4);
  }
  \foreach \y in {1,2,3,4} {
    \foreach \x in {1,2,3,4} \fill[gray] (\x,\y) circle (1.1pt);
  }
  \draw[very thick,teal!85!black] (0,3)--(4,3)--(4,4)--(5,3);
  \draw[very thick,teal!85!black] (0,1)--(4,1)--(4,2)--(5,1);
  \draw[very thick,teal!85!black] (0,-1)--(5,-1) (0,-2)--(5,-2);
  \draw[very thick,orange!75!black] (0,3)--(0,-2);
  \foreach \y/\i in {3/1,1/2,-1/3,-2/4} {
    \fill (0,\y) circle (1.7pt) (5,\y) circle (1.7pt);
    \node[left] at (0,\y) {$\ell_{\i}$};
    \node[right] at (5,\y) {$r_{\i}$};
  }
  \node at (2.5,-2.8) {$E_2$ with four tracks};
  \begin{scope}[xshift=6cm]
    \draw[very thick,orange!75!black] (0,3)--(0,-2);
    \draw[thick,gray] (2,3)--(2,-2);
    \foreach \y in {3,1,-1,-2} {
      \draw[very thick,teal!85!black] (0,\y)--(2,\y);
      \fill (0,\y) circle (1.7pt) (2,\y) circle (1.7pt);
    }
    \node at (1,-2.8) {$Q$};
  \end{scope}
\end{tikzpicture}
\caption{Tracks are teal and left crossbars orange. The right column
of $Q$ is identified with the next cell's left crossbar. The right
terminals of $E_q$ have no vertical edges in that cell.}
\end{figure}

A \emph{pinned sweep} is a path decomposition of a terminal-retaining
torso which starts at bag $L$ and ends at bag $R$. We measure it by
its largest bag size. Sweeps concatenate at their common end bag.
Indeed, all shared vertices are retained, so the torso of the joined
graph on the union of the retained sets is the union of the two torsos.
The cell $Q$ has a sweep of size at most $p+1$, swapping matching
endpoints one pair at a time. In the terminal-only torso of $E_q$ the
$2q$ grid ends form a clique. A sweep of size at most $p+q$ starts
at $L$, adds the grid right ends, drops the grid left ends, then
exchanges the ends of the remaining tracks in pairs, one at a time.

\begin{lemma}\label{lem:early}
If $P$ has a pinned sweep of size at most $p+q-1$, then
$\rho(P E_q Q^t)\le p+q-1$ whenever $0\le t\le \min(q-2,p-q-2)$.
\end{lemma}
\begin{proof}
Keep the chosen torso of $P$, the ends of $E_q$, and every vertex of
the tail. Write $a_i$ for the left ends of $E_q$ and write $S_i$ for
row $i$ of the tail, including its initial vertex $b_i$ at the right
end of $E_q$. Thus each $S_i$ has $t+1$ vertices. Omitting the core
grid creates a clique on its $2q$ neighbors
$a_1,\ldots,a_q,b_1,\ldots,b_q$.

Continue the sweep of $P$ from its all-$a$ bag. First process rows
$i=p,p-1,\ldots,q+1$, holding the unprocessed left ends
$a_1,\ldots,a_i$ until row $i$ is built. Keep the most recent row as
a frontier. To replace it by the next row, move along the columns in
order. Introduce the new vertex and then forget the old vertex in the
same column. Every vertical edge is covered at its exchange, and
horizontal edges of a row are covered as it is built. The edge from
$a_i$ to $b_i$ is covered while $a_i$ is still held. In the first row
there is no old row, so the first peak is at most $p+t+1$. Later
exchanges hold at most $p-1$ left ends and $t+2$ frontier vertices.

Keep $S_{q+1}$ and $a_1,\ldots,a_q$ and introduce $b_1,\ldots,b_q$
together to cover the clique. This uses $2q+t+1$ vertices. Drop
$a_1,\ldots,a_q$ and process rows $q,\ldots,1$ with the same frontier
rule, keeping the still unprocessed grid right ends
$b_1,\ldots,b_i$ through row $i$. If the new vertex is already held,
use it to cover the edge before forgetting the old vertex. These bags
have size at most $q+t+2$. Every vertex occurs in a contiguous interval.
The all-$a$ bag covers the crossbar of $E_q$. Every right terminal is
retained, and the final bag is unrestricted. For $t=0$ the same bags cover
the graph, with no vertical edges at the right ends of $E_q$.

The three bounds $p+t+1$, $2q+t+1$, and $q+t+2$ are all at most
$p+q-1$ under the hypotheses. This proves the claimed bound on $\rho$.
\end{proof}

For $p=6$, $q=3$, $t=1$, the bags reach size $8=p+q-1$ when building
row~6, exchanging rows~6 and~5, and covering the clique.

\section{A long tail forces a large bag}

A \emph{thin column} is an internal seam of a run of $Q$ cells, with
its vertical path through all $p$ tracks. These seams exclude both
the ends of $E_q$ and the global terminals.

\begin{lemma}\label{lem:late}
Let $Y$ be a concatenation of the constructed cells containing
$E_q$ and $p+q$ disjoint thin columns on each side of it.
Then $\rho(Y)\ge p+q$.
\end{lemma}
\begin{proof}
Put $w=p+q$. A bramble is a family of connected vertex sets any two
of which intersect or are joined by an edge. Its order is the least
size of a vertex set meeting all members. We build one of order at
least $w$ in which every member reaches the global terminals.

Within the core grid, augment each even row by its left terminal
and spoke, and each odd row by its right terminal and spoke.
Use all unions of an augmented row and a grid column as local sets.
Each cross contains exactly one terminal of $E_q$.
These crosses intersect one another. A set hitting every cross must
hit every augmented row or every column, using at least $2q$
vertices since the rows are disjoint, as are the columns. Also use
each of the $p-q$ single-edge tracks of $E_q$ as a separate local
set. They are disjoint from one another and from the core. Hitting
all local sets costs at least $w$.

For each local set $X$, extend every terminal of $E_q$ in $X$ along
its track to the corresponding global terminal. On each side on which
$X$ has a terminal, add one of the $w$ buffered columns from that side.
Use all choices of columns. Each resulting set is connected and meets
a global terminal. Two lifted crosses intersect in the core. A lifted
single-edge track contains a half-track and a column on each side.
It meets any other lifted set because every local set has a terminal
on at least one side and every chosen column crosses all tracks on
its side (Figure~\ref{fig:lift}). Thus the lifts form a bramble.

\input{figure_lift.tex}

To see its order, take a vertex set $H$ of size less than $w$.
Retain $H\cap V(E_q)$ and map any other hit on a half-track to its
unique terminal of $E_q$. The half-tracks are disjoint, so the resulting
set still has size less than $w$. It misses some local set $X$, which
means that $H$ misses $X$ and its half-tracks. On each required side
choose one buffered column disjoint from $H$. There is one since the
$w$ columns on that side are pairwise disjoint. The corresponding
lift is disjoint from $H$.

This bramble survives in every torso retaining the global terminals.
Indeed, its intersections with the retained set are nonempty,
connected and pairwise touching in the torso: passages through a
deleted component are replaced by edges of its neighborhood clique.
A set hitting all these intersections also hits the original bramble
(cf.\ Lemma 20.4 of~\cite{vdz}). The subtrees of bags meeting the
bramble members pairwise intersect in any tree decomposition of the
torso. By the Helly property, one bag hits every member and therefore
has at least $w$ vertices. Hence $\rho(Y)\ge w$.
\end{proof}

\paragraph{A second proof with saturation.}
Let $Y$ contain at least $5h+2$ cells before $E_q$ and at least
$5h+1$ after it, as required by Theorem~17.3 of~\cite{vdz}.
The pinned sweep width of $E_q$ is exactly $w=p+q$.
The upper bound is the sweep in \S2. For the lower bound, the local
grid crosses meet the ends of $E_q$, so in any retained torso they
force some bag to meet all crosses and hold at least $2q$ vertices
of the grid and its active ends (Lemma~20.4 of~\cite{vdz}).
Every bag of a pinned sweep also
meets each spectator edge, since its endpoints lie in opposite end
bags and their bag intervals overlap. These give $p-q$ other vertices.

Theorem 17.3 of~\cite{vdz} applies to every equally labelled
$h$-boundaried graph $Z$ of pinned sweep width at most $w$ and gives
$\Sigma(Y)\subseteq\Sigma(Z)$. Take the graph on the $2p$ terminals with a clique on
$L\cup\{r_1,\ldots,r_q\}$ and all other vertices isolated. The bags
$L$, the clique, $\{r_1,\ldots,r_q\}$ and $R$ give a pinned sweep of
size $w$. Every torso of $Z$ retains the clique, so $\rho(Z)=w$.
Signature inclusion implies $\rho(Y)\ge w$, the same late bound
with these larger buffers.

\section{Counting the changes}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Start with $Q^{2p-1}$. In order $q=2,\ldots,p-2$, append
$E_q Q^{t_q}$, where $t_q=\min(q-2,p-q-2)$. Immediately before stage
$q$ the prefix $P$ has a pinned sweep of size at most $p+q-1$, since
all its cells do. Thus $\rho(P E_q Q^{t_q})\le p+q-1$ by
Lemma~\ref{lem:early}.

For comparison, append $K=p+q+1$ copies of $Q$ to $PE_q$.
The initial run supplies $2p-2\ge p+q$ thin columns on the left,
and the comparison tail supplies $K-1=p+q$ on the right.
The left columns can lie far from $E_q$: the half-tracks reach them
through the earlier cells. By Lemma~\ref{lem:late},
$\rho(P E_q Q^K)\ge p+q$. If consecutive prefixes during the actual
$t_q$ copies of $Q$ had equal signatures, S4 would propagate that
equality until the short and comparison tails had the same
signature. Their values of $\rho$ differ. Adding $E_q$ also changes
the signature: otherwise S4 would give
$\Sigma(PQ^K)=\Sigma(PE_q Q^K)$, but $PQ^K$ admits a pinned sweep of
size at most $p+q-1$.

The number of strict changes after the initial run is therefore
\[
 \sum_{q=2}^{p-2}(1+t_q)=\left\lfloor\frac{(p-2)^2}{4}\right\rfloor.
\]
The $O(p)$ grid cells and $O(p^2)$ thin cells give $O(p^3)$ vertices.
The saturation proof gives the same count by starting with $5h+2$
copies of $Q$ and using $K=5h+1$. The upper bound is $5h^2+2h$
by Theorem~8.7 of~\cite{vdz}, compared with $h^2/16-O(h)$ here.
\end{proof}

\input{radial_fans.tex}

\section{Context and checks}

\paragraph{Relation to earlier work.}
Typical sequences and grid brambles are established tools~\cite{bk,bgk}.
Kelk, Stamoulis and Wu gave a treewidth-dependent rule for shortening
common chains~\cite[Theorem~5.2]{ksw}. For corner-attached ladders,
Marchand et al.\ give a threshold of length four~\cite[Theorem~2]{marchand}.
Chaplick et al.\ show tightness and use a bramble to force a one-step
increase in treewidth~\cite[\S4 and Lemma~6]{ladder}. Van der Zanden's
Theorem~17.3 gives saturation at signature level. The sharp order for
fans in reduced hosts remains open. The algorithm uses the fan bound
through an $O(\log r)$ encoding cost~\cite[\S8.2--8.3]{vdz}.

\paragraph{Finite checks.}
The corridor script checks $1{,}028$ short-tail decompositions of
model torsos and exact hitting numbers on five small buffered graphs.
The host script checks the prescribed face incidences, 3-connectivity,
radial distances and all the prefix discs for $p=6,7,8,9$. A third
script reconstructs both Rule~5.1 pieces in all 18 grid cells for
$p=6,\ldots,9$. The general bounds follow from the constructions above.
The scripts, reference outputs and run instructions are available in the
\href{https://github.com/nuuttikuosa/mathematics-research-artifacts/tree/c7e2941710cae9601f333959a2f12a263f852b96/planar-signature-chains-reproducibility}
{GitHub reproducibility package at commit \texttt{c7e2941}}.

\end{document}

%% file: figure_lift.tex
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=5.1mm,y=3.9mm,every node/.style={font=\small}]
  \foreach \y in {3,1,-1,-2} {
    \draw[thin,black!40] (-6,\y)--(-5,\y) (-4,\y)--(0,\y)
      (5,\y)--(9,\y) (10,\y)--(11,\y);
    \draw[thin,black!55,dotted] (-5,\y)--(-4,\y) (9,\y)--(10,\y);
  }
  \foreach \x in {-6,-4,-3,-2,-1,0,5,6,7,8,9,11}
    \draw[thin,black!40] (\x,3)--(\x,-2);
  \foreach \k in {1,2,3,4}
    \draw[thin,black!55] (1,\k)--(4,\k) (\k,1)--(\k,4);
  \draw[thin,black!45] (0,3)--(1,3) (0,1)--(1,1)
      (4,4)--(5,3) (4,2)--(5,1) (0,-1)--(5,-1) (0,-2)--(5,-2);
  \draw[very thick,red!75!black] (-6,3)--(4,3) (3,1)--(3,4) (-2,3)--(-2,-2);
  \draw[very thick,blue!75!black] (-6,-1)--(11,-1) (-3,3)--(-3,-2) (7,3)--(7,-2);
  \fill[orange!80!black] (-2,-1) circle (2.6pt);
  \node[above left] at (-6,3) {global left ends};
  \node[above right] at (11,3) {global right ends};
  \node at (2.5,-2.9) {$E_2$};
  \node at (-2,-2.9) {thin columns};
  \node at (7,-2.9) {thin columns};
\end{tikzpicture}
\caption{A lifted grid cross in red uses its left half-track and one
thin column. A lifted spectator track in blue uses both half-tracks
and one thin column per side. The marked intersection lies on the
cross's chosen column and the spectator's left half-track. The
buffers are drawn schematically.}
\label{fig:lift}
\end{figure}

%% file: radial_fans.tex
\section{Realizing the chain by radial geodesics}\label{sec:radial}

In the radial graph of a plane graph, primal vertices are adjacent to
the face nodes for their incident faces. We draw these incidence edges
inside their faces. On the sphere, two internally disjoint radial
paths with the same ends bound two discs. The piece in one disc is the primal subgraph
drawn there, with the primal vertices of the two paths as terminals.

We call a family a \emph{linked radial fan} when it satisfies the path,
rotation, size and linkage conditions of Definition~8.1 of~\cite{vdz}.
We use the term for 3-connected plane hosts with or without the global
reducedness assumption of that paper. In this section the two path ends
are face nodes, so $p$ internal primal vertices on each path give boundary
size $2p$. The first sector has no linkage requirement.

\begin{theorem}\label{thm:radial}
For every $p\ge6$ there is a 3-connected plane graph $J$ on $O(p^3)$
vertices, with distinct faces $x,y$ and a linked radial fan
$\gamma_0,\ldots,\gamma_m$ of shortest $x$--$y$ paths of length $2p$,
where
\[
 m=1+\left\lfloor\frac{(p-2)^2}{4}\right\rfloor .
\]
The fan's $m$ nested pieces have strictly decreasing signatures.
The width parameter can be taken to be $r=2p$.
\end{theorem}

\paragraph{The cell convention.}
Change $Q$ by keeping just its tracks and its left column path.
In $E_q$, add the diagonals across the top-left and bottom-right
corner squares, from the corner to its opposite vertex in the square.
Use the same cell names in this section. The modified $Q$ has the
same pinned sweep of size at most $p+1$. The diagonals lie in the omitted
grid core, so they leave the terminal torso of $E_q$ unchanged.
Thus the short-tail witness of Lemma~\ref{lem:early} still works. The
last column may lack vertical edges, which only removes edges from
the graph covered by the bags. In Lemma~\ref{lem:late} the crosses and
spectator edges are the same, and each required internal column still
lies in the left end of a thin cell. The diagonals leave the sets of
bramble vertices unchanged. In the saturation proof the grid bramble
and exact pinned sweep width survive for the same reasons. The proof
of Theorem~\ref{thm:main} therefore yields the same strict changes
with this convention.

Let $Y=Q^B E_2Q^{t_2}\cdots E_{p-2}Q^{t_{p-2}}$ be the compact
corridor of Theorem~\ref{thm:main}, with $B=2p-1$ and $N$ cells.
Close $YQ^2$ into a cylinder by identifying the corresponding ends.
Number seams cyclically from $0$ to $N+1$, and write $e(s,i)$ for
the vertex on seam $s$ and track $i$. Draw the cells as successive
rectangles around an annulus and cap its two boundary components by
faces $x$ and $y$. In a grid cell the top boundary follows the left
spoke at track~1, rises from row~2 to row~1 at the left grid edge,
crosses row~1 and takes the right spoke. The bottom boundary is the
last spectator track. Figure~\ref{fig:host} shows the construction.

\input{figure_host.tex}

\paragraph{Faces and connectivity.}
Write $g(c,j)$ for the grid vertex in column $c$ and row $j$ of a
given cell. For readability, left and right seam vertices of the cell
are denoted by $\ell_i$ and $r_i$. Every seam has its vertical path
in the cyclic graph. Besides the two caps, the faces are:
\begin{itemize}
\item In $Q$, one square between each pair of successive tracks.
\item In $E_q$, the grid squares, with the two corner squares split
by their diagonals. Between successive spokes on the left ($i<q$)
the face uses
$\ell_i,g(1,2i),g(1,2i+1),g(1,2i+2),\ell_{i+1}$.
On the right the corresponding list is
$r_i,g(2q,2i-1),g(2q,2i),g(2q,2i+1),r_{i+1}$.
\item Below the grid of $E_q$, one face follows the spoke from
$\ell_q$, the bottom row, one step up at the right, and the spoke
to $r_q$. It closes along $r_{q+1}\ell_{q+1}$ and the two seam
edges. The remaining faces are squares between successive spectator
tracks.
\end{itemize}

The graph is simple and connected. The tracks are joined at the
seams, and every grid is connected and meets its tracks. The listed
facial walks are cycles, so the graph is 2-connected. Any two
faces meet in at most one vertex or in a common edge and its ends.
For faces of different cells this follows from their seam
intersections, each a vertex or one seam edge. Within a grid cell,
the spoke faces form chains on the left and right, consecutive
members sharing a spoke. The face below the grid shares its two
outermost spokes with these chains and its spectator edge with the
first spectator square. A face outside the grid can share grid
vertices with an elementary grid face only on their common
perimeter arc. An elementary square touches such an arc in at most
one edge, except where the top cap turns at the top-left grid
corner and where the face below the grid turns at the bottom-right
corner. At each exception the diagonal puts the two perimeter
edges into separate triangles. The top cap meets the left and
right spoke chains only at their top spokes, and the bottom cap
meets only the lowest row of spectator squares. The caps are
disjoint.

To see why the face intersection property gives 3-connectivity,
suppose $\{u,v\}$ separates the graph. Every component of the
deletion has a neighbor of $u$ by 2-connectivity. In the rotation
at $u$, choose a component $K$ and count angles between an edge to
$K$ and an edge outside it. There are at least two such angles.
At least one avoids $uv$: there is an edge to another component,
and in the cyclic list with $uv$ removed there is a transition
from $K$ to its complement. The facial cycles of any two of these
angles are distinct and both contain $v$. Indeed, a facial cycle
entering $K$ from $u$ cannot leave it by revisiting $u$. If one
angle avoids $uv$, its face lacks that edge. This contradicts the
intersection property. Hence $J$ is 3-connected.

\paragraph{Paths and their pieces.}
For each seam $s$, let $f_{s,i}$ be the face to its left incident
with the seam edge $e(s,i)e(s,i+1)$. The face list gives a distinct
face for each $1\le i<p$ within the preceding cell. Define
\[
 x,e(s,1),f_{s,1},e(s,2),\ldots,f_{s,p-1},e(s,p),y .
\]
Call this path $\gamma^{(s)}$. It has length $2p$. Different seams use disjoint
primal vertices and faces in different cells. Their order at $x$
is the cyclic seam order. The tracks themselves are $p$ disjoint
cycles running around the annulus, each separating $x$ from $y$.
Every radial $x$--$y$ path therefore meets at least one primal
vertex of each cycle and has length at least $2p$.

\begin{seamlemma}
For $0\le s<s'\le N$, take the closed disc between $\gamma^{(s)}$
and $\gamma^{(s')}$ on the side containing the interior of a track of cell $s$.
Its primal piece consists exactly of cells $s,\ldots,s'-1$,
including the seam edges at $s$ and excluding those at $s'$.
\end{seamlemma}

\begin{proof}
The path at $s$ stays on the left of the seam. More precisely,
inside $f_{s,i}$ its two incidence edges run between the ends of
the seam edge through the interior of that face. They can be drawn
arbitrarily close to that edge on its left. At a seam vertex the
left-cell edges lie in the sector between the two incidence
arcs on the left, while the seam edges and the right-cell edges
lie on the other side. The two cap arcs extend each cut to $x$
and $y$ without crossing primal edges. Each of the two blocks of
cells between the cuts is joined across seams disjoint from both
cuts. The blocks lie on opposite sides by the local separation at
the bounding seams. The chosen track interior therefore selects
cells $s,\ldots,s'-1$, with the seam edges at $s$ on this side and
those at $s'$ on the other.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:radial}]
Select the paths at seams $0,B,B+1,\ldots,N$, in that order.
The first sector consists of $Q^B$. Each subsequent sector consists
of one cell and has $p$ disjoint linking paths. Globally, the selected
disc contains exactly $Y$. In the notation of~\cite{vdz}, take
$b=r=2p$ and a piece-size bound at least $\max\{|V(Y)|,2r\}$.
For the parameter convention of Section~5, take a large enough
integer $k>r$ and use $\lfloor((k-r)/3.182)^2\rfloor$ as this bound.
The $a$-th piece is the prefix on $B+a-1$ cells, with terminals in
track order. The compact chain has a strict change at every step
after $B$ by the argument above, and successive signatures are
nested by Lemma~8.5 of~\cite{vdz}. This gives exactly
$m=N-B+1$ pieces. The closing cells add only $O(p)$ vertices.
\end{proof}

\begin{corollary}\label{cor:radial}
For even $r\ge12$, let $f(r)$ be the largest number of nested
pieces of a linked radial fan in a 3-connected plane graph, with
face-node ends, $b\le r$, and a strictly decreasing signature chain.
Then
\[
 \left\lfloor\frac{r^2}{16}\right\rfloor-\frac r2+2
 \ \le\ f(r)\ \le\ 10r^2+4r+4 .
\]
\end{corollary}

\begin{proof}
For the lower bound substitute $p=r/2$ in
Theorem~\ref{thm:radial}, keeping the floor. For the upper bound
use the counting part of the proof of Lemma~8.2 of~\cite{vdz}.
That proof uses reducedness through Lemma~8.3, whose strict-chain
conclusion is an assumption here.
Lemma~8.8 groups pairs of linked sectors into corridor cells using
their plane geometry. Equality of two successive corridor signatures
would, by S4 with the first piece fixed, equate two signatures in
the given strict chain. Thus the corridor has at least
$\lfloor(m-1)/2\rfloor-1$ strict changes when $m\ge5$.
Theorem~8.7 bounds this number by $5b^2+2b$. The cases $m<5$ are
immediate, and $b\le r$ gives the result.
\end{proof}

\paragraph{The host admits a reduction.}
At the top-left grid corner put $v=g(1,1)$, $a=g(1,2)$,
$u=g(2,1)$ and $c=g(2,2)$. The diagonal is $vc$.
Let $F$ and $G$ be the squares outside the corner square incident
with $ac$ and $uc$, respectively, and let $T'$ be the triangular
face $vuc$. The radial noose $(v,x,a,F,c,T',v)$ bounds the
triangle $vac$. The noose $(a,x,u,G,c,F,a)$ bounds the
four-vertex piece made up of the two triangles of the corner square,
with terminals $a,u,c$. Its torso on those terminals is $K_3$,
so every characteristic of the triangle is realised by this torso.
Contracting $va$ gives a rooted $K_3$ minor, so S3 gives the reverse
signature inclusion. Permuting the terminals is an automorphism of
$K_3$, so the two pieces are alike under any cyclic-order-preserving
identification of their terminals. They have
three and four vertices and both nooses have length six, so
Rule~5.1 of~\cite{vdz} applies with our parameters. Tightness for
reduced hosts remains open.

%% file: figure_host.tex
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=6.5mm,y=5mm,every node/.style={font=\small}]
  \fill[blue!7] (0,0) rectangle (16,4);
  \fill[blue!15] (0,0) rectangle (4,4);
  \fill[orange!12] (-1.6,0) rectangle (0,4);
  \fill[orange!12] (16,0) rectangle (17.6,4);
  \draw (-1.6,0)--(17.6,0) (-1.6,4)--(17.6,4);
  \foreach \s in {0,4,6,8,10,12,16}
    \draw[very thick,teal!80!black] (\s,0)--(\s,4);
  \draw[densely dotted,thick] (12.6,2)--(15.4,2);
  \foreach \s/\labeltext in {0/{\gamma_0},4/{\gamma_1},6/{\gamma_2},16/{\gamma_m}}
    \node[below] at (\s,0) {$\labeltext$};
  \node at (2,2.4) {$Q^B$};
  \node at (2,1.35) {$A_1$};
  \node at (5,2) {$E_2$};
  \node at (7,2) {$E_3$};
  \node at (9,2) {$Q$};
  \node at (-0.8,2) {$Q$};
  \node at (16.8,2) {$Q$};
  \node[above] at (8,4) {top cap \(x\)};
  \node[below] at (8,-0.65) {bottom cap \(y\)};
\end{tikzpicture}
\caption{The annulus cut open at the seam in the closing run $Q^2$.
The two ends of the drawing are identified. The first disc contains
$Q^B$, and subsequent discs each contain one cell. The labelled paths
run just to the left of their seams, with the caps supplying their ends.}
\label{fig:host}
\end{figure}